\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{bracerightbt}{23AD}
  \pdfglyphtounicode{braceex}{23AA}
\fi
\usepackage{xcolor}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Difunctional completion by reversible operations}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Sharp Bounds for Difunctional Completion by Reversible Operations},
  pdfkeywords={difunctional relations, quasigroups, Latin squares, reversible computation, partition refinement}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\DeclareMathOperator{\lcm}{lcm}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\allowdisplaybreaks[2]
\begin{document}
\title{\vspace{-29pt}Sharp Bounds for Difunctional Completion\\by Reversible Operations}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{\vspace{-25pt}}
\maketitle\vspace{-8pt}
\begin{abstract}
A configuration has an input and an output. Given configurations displaying
$(u,b),(a,b),(a,v)$, we ask how many binary updates produce one displaying
$(u,v)$ while returning the last two configurations exactly. The updates
are translations of a fixed quasigroup and their inverses. If left translations
respect input equality and right translations respect output equality, in
both directions, the sharp worst-case cost is six. It falls to four if left
translations also respect output equality. A 27-element example requires six moves even if right translations
also preserve and reflect input equality. We characterize the finite tables of reading multiplicities
that admit such operations. Without inverse instructions a midpoint family
has exact cost $2\sqrt{|T|}/3$. Finally, we determine the minimum number
of stable classes needed for each possible depth of observation refinement
under all translations of one orientation.
\end{abstract}


\section{The completion problem}\label{sec:problem}
Let $T$ be a nonempty set with two readings $i:T\to I$ and $o:T\to O$.
Use only the labels that occur, so both maps are onto. Write
\[
 T_{u,b}=\{x:i(x)=u,\ o(x)=b\},\qquad
 uRb\quad\Longleftrightarrow\quad T_{u,b}\ne\varnothing .
\]
A relation is \emph{difunctional} if
\begin{equation}\label{eq:rect}
  uRb,\quad aRb,\quad aRv\quad\Longrightarrow\quad uRv .
\end{equation}
Equivalently, every connected component of the bipartite graph of $R$
is complete bipartite. Indeed, one can shorten any odd path of length
at least three by applying \eqref{eq:rect} to its first three edges.
On $T$ this condition says that the two equivalence relations of equal
readings permute. A chain $X\mathrel{(\ker o)}Y\mathrel{(\ker i)}Z$
must admit $X\mathrel{(\ker i)}W\mathrel{(\ker o)}Z$, and taking converses
gives the reverse inclusion.

We ask for an explicit change of three labelled slots
\begin{equation}\label{eq:slots}
 (X,Y,Z)\longmapsto(W,Y,Z),\qquad
 X\in T_{u,b},\ Y\in T_{a,b},\ Z\in T_{a,v},\ W\in T_{u,v}.
\end{equation}
The three initial configurations must be jointly available.
A slot holds the whole configuration, including any information hidden by
the readings. Equal values may occupy distinct slots. The receiver $X$
may be consumed, but each helper must return to its own slot with its
original value. A route through the other three edges of $R$ does not
supply a member of $T_{u,v}$. Even reversible exchanges of $X$ with
$Y$ and of $Y$ with $Z$ cannot produce a fourth pair if $T$ consists
only of those three corners with $u\ne a$ and $b\ne v$.

\paragraph{Instructions.}
Fix a quasigroup $(T,*)$. Thus $L_p(q)=p*q$ and $D_q(p)=p*q$
are permutations for each fixed operand. Write $p\backslash r=L_p^{-1}(r)$
and $r/q=D_q^{-1}(r)$. One instruction chooses two distinct slot indices.
If their current values are $p,q$, replace only the first by one of
\begin{equation}\label{eq:moves}
 p*q,\qquad q*p,\qquad p/q,\qquad q\backslash p .
\end{equation}
All four cost one. No outside constants, copies, free permutations of slots
or additional storage of configurations are allowed. The choice of a move
may depend on the entire current triple. We minimize the number of moves
to \emph{any} state in \eqref{eq:slots} with the required final readings.
We count preparation only. A subsequent use of $W$ is outside the model.

\paragraph{Comparisons.}
Our basic assumptions for all $p,q,s,t\in T$ are
\begin{equation}\label{eq:sides}
\begin{aligned}
 i(s)=i(t)&\ \Longleftrightarrow\ i(p*s)=i(p*t),\\
 o(s)=o(t)&\ \Longleftrightarrow\ o(s*q)=o(t*q).
\end{aligned}
\end{equation}
Each held value is fixed as an element of $T$. The first test leaves
open how replacing $p$ by a different element of the same input class
affects the input of the product. The second leaves the analogous
question open for $q$. We shall single out one additional test
\begin{equation}\label{eq:extra}
 o(s)=o(t)\ \Longleftrightarrow\ o(p*s)=o(p*t).
\end{equation}

\begin{theorem}[Sharp costs]\label{thm:main}
The supremum of the minimum cost of \eqref{eq:slots} under
\eqref{eq:sides} is six, even if right translations must also preserve
and reflect input equality. Under \eqref{eq:sides} and \eqref{eq:extra}
it is four, even if both readings are compatible in both orientations.
In each case a single fixed sequence works for all instances of the
respective class, and a finite instance attains the bound.
\end{theorem}

Sections~\ref{sec:words} and~\ref{sec:lower} prove the theorem.
Section~\ref{sec:profile} answers the converse existence question for a
prescribed finite multiplicity table $(|T_{u,b}|)$. Section~\ref{sec:positive}
examines forward instructions and partial operations.
Section~\ref{sec:observe} determines the cost in observation rounds of
obtaining the two comparisons from raw readings. Those rounds test
continuations of a single state and are distinct from slot updates.

\paragraph{Relation to earlier work.}
Difunctionality goes back to Riguet \cite{Riguet}. For its role in
Mal'cev categories see \cite{Gran}. A quasigroup with divisions already
belongs to a congruence-permutable variety \cite{Mayr}. One familiar
Mal'cev term is
$(x/(y\backslash y))*(y\backslash z)$ \cite[Ch.~II, \S12]{BS}.
If both reading kernels are congruences, applying a Mal'cev term to the
three configurations gives the desired readings. Here each kernel is
tested in only one orientation. Moreover, evaluation of a term on paper
can reuse variables and discard intermediate values without paying for
restoration.

Single-register assignments occur in memoryless computation \cite{GR},
and reversal of temporary computations is central to Bennett's
construction \cite{Bennett}. For a group the moves \eqref{eq:moves}
are the elementary product replacement moves on triples, usually studied
on generating tuples \cite{Pak}. Our vertices may be arbitrary triples,
the product need not be associative, and the target fixes two full
coordinates while prescribing only the readings of the third.

\section{Two words with exact return}\label{sec:words}
In the quasigroup language consider
\begin{equation}\label{eq:terms}
 m_6(x,y,z)=(x/z)*((y/z)\backslash z),\qquad
 m_4(x,y,z)=y\backslash\bigl(((y*x)/y)*z\bigr).
\end{equation}
Both satisfy $m(x,y,y)=x$ and $m(y,y,z)=z$ in every quasigroup.
For $m_6$ use $(y/y)\backslash y=y$ and left cancellation in the
second identity. For $m_4$ use $((y*x)/y)*y=y*x$ and $(y*y)/y=y$.
These identities alone do not transport the two readings under the
one-sided hypotheses.

\begin{proposition}[Transport of whole cells]\label{prop:transport}
Fix $Y,Z$ with $i(Y)=i(Z)$, $o(Y)=b$ and $o(Z)=v$.
Under \eqref{eq:sides}, $X\mapsto m_6(X,Y,Z)$ is a permutation
of $T$ preserving every input value and mapping $T_{u,b}$ bijectively
onto $T_{u,v}$ for each $u$. It can be executed in six moves.
With \eqref{eq:extra}, the same statements hold for $m_4$ in four
moves on the receiver alone.
\end{proposition}
\begin{proof}
Write $P=X/Z$, $A=Y/Z$ and $B=A\backslash Z$. The following
table lists the full slot contents after each move.
\begin{center}
\begin{tabular}{@{}clccc@{}}
\toprule
Step & Change & First & Second & Third\\
\midrule
0 & Initial values & $X$ & $Y$ & $Z$\\
1 & $P=X/Z$ & $P$ & $Y$ & $Z$\\
2 & $A=Y/Z$ & $P$ & $A$ & $Z$\\
3 & $B=A\backslash Z$ & $P$ & $A$ & $B$\\
4 & $W=P*B$ & $W$ & $A$ & $B$\\
5 & $A*B=Z$ & $W$ & $A$ & $Z$\\
6 & $A*Z=Y$ & $W$ & $Y$ & $Z$\\
\bottomrule
\end{tabular}
\end{center}
Since $A*Z=Y$ and $A*B=Z$ have equal inputs, reflection gives
$i(Z)=i(B)$. Thus $i(P*B)=i(P*Z)=i(X)$ for every $X$.
Moreover,
\[
 o(P*B)=o(Z)\ \Longleftrightarrow\ o(P)=o(A)\
 \Longleftrightarrow\ o(X)=o(Y).
\]
The receiver permutation is $D_BD_Z^{-1}$, with composition read from
right to left. This proves both inclusion and surjectivity on the cells.

For $m_4$ use
\begin{equation}\label{eq:four}
 X\xrightarrow{L_Y} S\xrightarrow{D_Y^{-1}} P'
  \xrightarrow{D_Z} U\xrightarrow{L_Y^{-1}} W .
\end{equation}
Since $P'*Y=S$ and $P'*Z=U$ have equal inputs, $i(W)=i(X)$.
By \eqref{eq:extra} and the second comparison in \eqref{eq:sides},
\[
 o(X)=o(Y)\ \Longleftrightarrow\ o(S)=o(Y*Y)
 \ \Longleftrightarrow\ o(P')=o(Y)
 \ \Longleftrightarrow\ o(U)=o(Y*Z)
 \ \Longleftrightarrow\ o(W)=o(Z).
\]
Again the composite is a permutation. The comparison with $Y*Y$ requires no separate evaluation or extra copy of $Y$.
\end{proof}

The proposition proves the upper bounds and \eqref{eq:rect}.
With $k$ receivers and the same pair of helpers, one may form all
$X_j/Z$, prepare $A,B$ once, apply $D_B$ to each receiver and restore
the helpers. This costs $2k+4$ moves. In \eqref{eq:four} a single
externally switchable helper could instead supply $Y,Y,Z,Y$ in order.
The two switches would have to be supplied and costed separately.

\begin{proposition}[A specified two-move word]\label{prop:two}
Under \eqref{eq:sides} the word $(X/Y)*Z$ works for every triple
in \eqref{eq:slots} if and only if
\begin{equation}\label{eq:diag}
 i(Y)=i(Z)\quad\Longrightarrow\quad o(Y/Y)=o(Z/Z).
\end{equation}
\end{proposition}
\begin{proof}
Writing $P=X/Y$ gives $i(P*Z)=i(P*Y)=i(X)$ and
$o(P)=o(Y/Y)$. Comparing $P*Z$ with $(Z/Z)*Z$ shows that output
success is equivalent to $o(P)=o(Z/Z)$. For necessity take the
slot values $X=Y$.
\end{proof}
A common left identity suffices for \eqref{eq:diag}. This criterion
concerns one word only. It does not classify every two-move program.

\section{Lower bounds}\label{sec:lower}
In this section the readings are coordinates, so $W$ is unique.
In the first two examples take
\begin{equation}\label{eq:corners}
 X=(1,0),\qquad Y=(0,0),\qquad Z=(0,1),\qquad W=(1,1).
\end{equation}

\subsection{Four moves are necessary}
On $\FF_7^2$ put $p*q=3p+5q$. All four comparisons hold. Since
$3+5=1$ and $3\cdot5=1$ in $\FF_7$, every allowed move has the form
$p\mapsto ap+(1-a)q$ with $a\in\{3,5\}$. Delete any moves that leave
the state unchanged. In a path of length at most three the receiver
must change. Each helper that changes must change at least twice.
Thus if a helper changes, the receiver moves only once and can keep
input $1$ only by holding an element with input $1$. A helper starts
with input $0$ and, after its first move, can have only input
$0,1-3$ or $1-5$. None equals $1$.

If only the receiver moves, the product of its multipliers must be
$1$. Since $3$ has order six and $5=3^{-1}$, the only possibility in
one to three moves is a pair of inverse multipliers. With $a$ the
second multiplier and $v_1,v_2\in\{0,1\}$ the held outputs, the
resulting output is $(1-a)(v_2-v_1)$. It lies in
$\{0,\pm2,\pm4\}$ modulo seven and cannot equal $1$.
This proves the four-move lower bound without enumeration.

\subsection{Six moves are necessary}
On $\ZZ/3\ZZ\times\ZZ/9\ZZ$ put
\begin{equation}\label{eq:small}
 (x,b)*(y,v)=\left(-x-y,\
 \begin{cases}
  1-b+2v,&y=0,\\
  1+2b-v,&y\ne0 .
 \end{cases}\right)
\end{equation}
Either hold recovers the unknown first coordinate from the product.
The unknown second coordinate then has a unit coefficient. Both
translations respect and reflect input equality, and right translations
do the same for output equality. The left translation by $(0,0)$
takes $(0,1)$ and $(1,1)$ to different outputs, $3$ and $0$.
The changed values of the six-move path in order are
\[
 (2,3),\quad (0,3),\quad (0,6),\quad (1,1),\quad (0,1),\quad (0,0).
\]

For precision, form a graph on ordered triples, with one edge for each
possible update \eqref{eq:moves}. The graph is undirected since the
other slot is held unchanged. Let $B_d(s)$ be the closed ball of
radius $d$. The entire finite calculation is specified by the following
algorithm. It uses sets of tuples, so repeated neighbours count once.
\begin{verbatim}
ball(s,d):
    seen = {s}
    layer = {s}
    repeat d times:
        next = empty set
        for t in layer:
            for (k,l) in ordered distinct slots:
                p,q = t[k],t[l]
                for w in [p*q,q*p,solve(r*q=p),solve(q*r=p)]:
                    insert replace(t,k,w) into next
        layer = next minus seen
        seen = union(seen,layer)
    return seen
\end{verbatim}
Take $s=(X,Y,Z)$ and $t=(W,Y,Z)$. The successive layer sizes
at $s$ through radius two are $1,9,65$, and those at $t$ through
radius three are $1,9,65,406$. The two resulting sets satisfy
\[
 |B_2(s)|=75,\qquad |B_3(t)|=481,\qquad
 |B_2(s)\cap B_3(t)|=0 .
\]
Each division in the algorithm can be implemented simply by trying
the 27 elements for the unknown $r$. Every path of length at most five
would meet both balls at a common vertex. This excludes adaptive
choices as well, and finishes the proof of Theorem~\ref{thm:main}.

\subsection{Extra copies and immobile helpers}
\begin{corollary}[Extra copies]\label{cor:copies}
The worst-case costs six and four persist if arbitrarily many
additional slots initially containing copies of $X,Y,Z$ may be used,
with every nonreceiver slot required to return exactly.
\end{corollary}
\begin{proof}
Take $d=2$ for the four-move claim and $d=3$ for the six-move claim.
Discard moves leaving the state unchanged. In a path of length at most $2d-1$, at most $d-1$
nonreceiver slots change, as each must change at least twice.
Keep $d-1$ such slots, padding with extra copies if necessary, and
allow $X,Y,Z$ as permanently available holds. This enlarges the set of
possible paths. The initial helper values need only be enumerated as
multisets, since a simultaneous relabelling of auxiliary indices at both
ends preserves paths.

For four moves use \eqref{eq:corners} on $\FF_{13}^2$ with
$p*q=5p+6q$, which satisfies all comparisons. For six, use $\FF_{1019}^2$, $f(t)=1+t^2$,
$g(t)=f(t+1)$, and
\[
 (x,b)*(y,v)=(f(b)x+g(b)y+b,\ g(y)b+f(y)v+y).
\]
Take $X=(1,3),Y=(2,3),Z=(2,4),W=(1,4)$. Both functions
are nonzero everywhere since $1019$ is prime and $-1$ is a nonsquare.
Holding the left factor determines $y$ first, then $v$. Holding the
right determines $b$ first, then $x$. This proves the quasigroup
property and \eqref{eq:sides}.

In the ball algorithm use $d$ mutable slots, including the receiver.
For each changed index take $q$ from the other mutable slots
\emph{and} from the three permanent holds. The following are the
ball sizes at radii $d-1,d$ about $(X,H),(W,H)$ respectively, where
$H$ is the displayed helper tuple. Each intersection is empty.
\begin{center}
\begin{tabular}{@{}crrr@{\qquad\qquad}crrr@{}}
\toprule
$H$ & $|B_1|$ & $|B_2|$ & $|\cap|$ & $H$ & $|B_2|$ & $|B_3|$ & $|\cap|$\\
\midrule
$X$ & 19 & 449 & 0 & $XX$ & 991 & 54184 & 0\\
$Y$ & 18 & 411 & 0 & $XY$ & 1007 & 55133 & 0\\
$Z$ & 19 & 449 & 0 & $XZ$ & 1007 & 55119 & 0\\
    & & & & $YY$ & 1007 & 54182 & 0\\
    & & & & $YZ$ & 1015 & 55128 & 0\\
    & & & & $ZZ$ & 1007 & 54172 & 0\\
\bottomrule
\end{tabular}
\end{center}
This excludes every shorter path. The upper bounds ignore extra slots.
\end{proof}

\begin{example}[Fixing both helpers throughout]\label{ex:immobile}
On $\FF_2\times\FF_2^2$ write $J$ for exchange
of the last two bits and $e=(1,0)$. Set
\[
  (x,b)*(y,v)=
  \begin{cases}
      (x+y,b+Jv),& y=0,\\
      (x+y,Jb+v),& y=1 .
  \end{cases}
\]
Each fixed hold gives a permutation by solving
the first bit before the two remaining ones.
Both one-sided tests hold. Take
$X=(1,0), Y=(0,0), Z=(0,e)$, using vector
zero at the second position. With these helpers
fixed, changes of the receiver and their inverses
keep its first bit equal to one and add only
zero or $Je$ to its output. They cannot reach
$(1,e)$. Temporary alteration followed by exact
return is therefore a real resource.
\end{example}

\section{Which reading tables admit the operations?}\label{sec:profile}
We now fix the readings but allow a choice of quasigroup. This separates
an existence question about a Latin square from a length question in
one specified square. Amalgamation of Latin squares also studies the
effect of grouping rows, columns and symbols \cite{Hilton}. Here the
groupings are tied to the same two readings on all three copies of $T$,
and individual translations have to induce permutations of labels.

\begin{theorem}[Finite realization]\label{thm:profile}
Let $T$ be finite. There is a quasigroup on $T$ satisfying
\eqref{eq:sides} if and only if the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each component $c$ of $R$ is a complete rectangle, with
$r_c$ input labels and $s_c$ output labels.
\item All cells in $c$ have the same positive size $h_c$.
\item The two numbers $N=r_ch_c$ and $M=s_ch_c$ are each independent of $c$.
\end{enumerate}
There is such a table also satisfying \eqref{eq:extra} if and only if
\textup{(i)--(iii)} hold with all triples $(r_c,s_c,h_c)$ identical.
In that case both comparisons can hold in both orientations.
\end{theorem}
\begin{proof}
Write $U_b=o^{-1}(b)$ and $V_a=i^{-1}(a)$. The left translations
act transitively in the sense that any $x$ can be sent to any $y$ by
$L_{y/x}$. Each carries an entire input class onto an input class,
by bijectivity and reflection. Hence all $V_a$ have a common size $M$.
The same reasoning with right translations gives a common size $N$
for the $U_b$. The rectangles follow from Proposition~\ref{prop:transport}.

\emph{Cell sizes.} On the subtable $U_b\times V_a$ the readings have
the form
\[
              (i(p*q),o(p*q))=(F(p),G(q)).
\]
Indeed the held-left comparison makes the first label independent of the
choice of $q$ in $V_a$, and the held-right comparison gives the second
independence. For fixed $q$, $D_q$ maps $U_b$ bijectively onto
$U_{G(q)}$. Hence $\operatorname{im}F$ consists of all input neighbours
of $G(q)$. Dually $\operatorname{im}G$ is the set of all output neighbours
of $F(p)$. The resulting label pairs fill one component.
For $u\in\operatorname{im}F$ and $v\in\operatorname{im}G$, fixing
$q\in G^{-1}(v)$ gives a bijection $F^{-1}(u)\to T_{u,v}$,
and fixing $p\in F^{-1}(u)$ gives a bijection $G^{-1}(v)\to T_{u,v}$.
Thus the restricted subtable is a Latin square on that cell. The equality
\[
 |F^{-1}(u)|=|T_{u,v}|=|G^{-1}(v)|
\]
makes the size constant across the component. Every element occurs as
a product, so this proves (ii) everywhere. Counting each output and
input class gives (iii).

\emph{Construction.} Assume (i)--(iii). Write $N/M=r_0/s_0$ in
lowest terms. Then $r_c=r_0d_c$, $s_c=s_0d_c$ for positive integers
$d_c$. Put $d=\sum_c d_c$ and partition $\ZZ/d\ZZ$ into sets $E_c$
of sizes $d_c$. Index the output labels by pairs $(x,j)$ with
$x\in\ZZ/d\ZZ$, $0\le j<s_0$, and the input labels by $(y,k)$ with
$0\le k<r_0$ and $y\in\ZZ/d\ZZ$. These two indexings are arbitrary.
Assign to a block $(b,a)=((x,j),(y,k))$ the component $c$ for which
$x+y\in E_c$. For each fixed $b$, precisely $r_c$ choices of $a$
are assigned $c$. Number these choices bijectively by
$\gamma_b(a)\in\ZZ/r_c\ZZ$. For fixed $a$ number the $s_c$ choices
of $b$ assigned $c$ by $\delta_a(b)\in\ZZ/s_c\ZZ$.

Within each component, identify a configuration with its local input,
local output and index in the cell, using residues modulo $r_c,s_c,h_c$.
Independently number each $U_b$ from $0$ to $N-1$ and each $V_a$ from
$0$ to $M-1$. For $p\in U_b$ of number $\ell$ and $q\in V_a$ of
number $m$, define $p*q$ to be the element of the assigned component
$c$ with local coordinates
\begin{equation}\label{eq:build}
 \left(\gamma_b(a)+\ell,\ \delta_a(b)+m,\
 \left\lfloor\ell/r_c\right\rfloor+\left\lfloor m/s_c\right\rfloor\right)
 \pmod{(r_c,s_c,h_c)} .
\end{equation}
Fix $p$. A desired component and local input determine $a$ uniquely.
The output then gives $m\bmod s_c$, and the last coordinate gives the
quotient $\lfloor m/s_c\rfloor$ uniquely since $M=s_ch_c$. This recovers
$q$ and shows that the induced input map is a permutation. With $q$
fixed, the component and output determine $b$, and the other coordinates
recover $\ell$ in the same way. This proves \eqref{eq:sides} and the
Latin property.

\emph{Extra comparison.} Under \eqref{eq:extra} each $L_p$ permutes
both sets of labels and carries each cell bijectively onto the corresponding
cell. The induced graph automorphisms are transitive on edges, by
transitivity on $T$. Thus all component triples agree. Conversely, for a
common triple $(r,s,h)$ and $k$ components, label $T$ by the product of
cyclic groups of orders $k,r,s,h$. The readings retain coordinates
$(1,2)$ and $(1,3)$ respectively. Coordinatewise addition has all four
comparisons.
\end{proof}

\begin{example}[An obstruction of order six]\label{ex:six}
The two components $(1,1,2)$ and $(2,2,1)$ have $N=M=2$.
They admit \eqref{eq:sides}, but no quasigroup satisfying
\eqref{eq:sides} on these readings can also satisfy \eqref{eq:extra}. This is the smallest possible order for the distinction.
Indeed $H=d_ch_c$ is independent of $c$, and unequal triples require
unequal $d_c$. Then $H\ge2$, $\sum d_c\ge3$ and
$|T|=r_0s_0H\sum d_c\ge6$.
\end{example}

\begin{corollary}[Changing the operation]\label{cor:loop}
If a quasigroup on $T$ satisfies \eqref{eq:sides}, there is a loop
operation on $T$ satisfying the same comparisons for which two moves suffice.
\end{corollary}
\begin{proof}
For fixed $p,q$ take the classical principal loop isotope \cite{Albert}
\[
                 x\circ y=(x/q)*(p\backslash y).
\]
Its identity is $p*q$. The left and right translations are respectively
$L_{x/q}L_p^{-1}$ and $D_{p\backslash y}D_q^{-1}$, so they retain the
required comparisons. Apply Proposition~\ref{prop:two} to $\circ$.
\end{proof}
This changes the primitive operation. The parameters $p,q$ and the
new translations are not free instructions in the original graph.

\section{Forward moves and partial operations}\label{sec:positive}
We now permit only $p\mapsto p*q$ or $p\mapsto q*p$ with $q$ held.
The number of slots is again three.

\begin{proposition}[Returning translations]\label{prop:cycles}
Suppose a total binary operation satisfies the forward implications in
\eqref{eq:sides}, and every point of every translation lies on a finite
cycle. Then forward moves suffice. If $r,s$ are the periods of $X,Y$
under $D_Z$ and $t$ the period of $Z$ under $L_{Y/Z}$, the construction
uses $r+s+t$ moves. For $|T|=n<\infty$ this is at most $3n$.
\end{proposition}
\begin{proof}
Each translation is a permutation since its cycles cover $T$. If two
points have periods $j,k$, the power $jk$ fixes both. Equality of
readings after one step implies equality before it by applying the
forward comparison $jk-1$ more times. Replace the first three inverses
in the six-move program by $r-1,s-1,t-1$ forward moves, respectively,
then make its last three moves.
\end{proof}

On a finite set injectivity of the translations suffices for the return hypothesis.
The construction uses local period information. With the extra comparison,
one also gets a bound of $n-1$ by keeping the helpers fixed. In fact,
each inverse in \eqref{eq:four} can be replaced by forward moves on its
cycle, and a shortest path in the resulting receiver graph has no repeated
vertices. This bound for fixed helpers is exact for $n\ge2$. On
$\ZZ/n\ZZ$ with addition, constant input and identity output, take
$X=Y=1$ and $Z=0$. Each step adds zero or one and the goal is zero.

\begin{theorem}[Exact cost with movable helpers]\label{thm:midpoint}
Let $m=3^k$, $k\ge1$, and take $T=(\ZZ/m\ZZ)^2$ with coordinate
readings and $p*q=(p+q)/2$. For \eqref{eq:corners}, the forward
minimum with exact return is $2\cdot3^{k-1}=2\sqrt{|T|}/3$.
With inverses the minimum is two.
\end{theorem}
\begin{proof}
All comparisons hold. Append a $1$ to the two coordinates of each
slot and let $\Delta$ be the determinant of the resulting three rows
in slot order. Each forward move averages one row with another, so
multilinearity gives $\Delta'=\Delta/2$. The initial and required final
determinants are both $-1$. Thus a successful path of positive length
$\ell$ requires $2^\ell=1\bmod 3^k$, even when helpers move.
The order is $e=2\cdot3^{k-1}$. Indeed $4=1+3$, and cubing
$1+3^ju$ for $j\ge1$, $3\nmid u$, raises the exact exponent of
three in the difference from $1$ by one. Consequently $4$ has order
$3^{k-1}$, and the order of $2$ is even by reduction modulo three.

First average $X$ with $Z$, then average the receiver with $Y=0$
another $e-1$ times. The answer is $2^{-e}(X+Z)=W$. With inverse
moves one can instead double the first average by undoing $D_Y$.
No single move works, since the only possible new receiver values are
$X/2,(X+Z)/2,2X,2X-Z$, all different from $W$.
\end{proof}

\begin{proposition}[A single schedule for all small tables]\label{prop:blind}
Put $E_j=\lcm(1,\ldots,j)$ for $j\ge1$. For $N\ge2$ a fixed forward word of
length $3E_N$ works under \eqref{eq:sides} on all quasigroups of
order at most $N$. Conversely, for any such universal word the numbers
of right and left translations are each divisible by $E_{\lfloor\sqrt N\rfloor}$.
In particular its length is at least $2^k/(k+1)$ for $k=\lfloor\sqrt N\rfloor$.
\end{proposition}
\begin{proof}
Use $E_N-1$ repetitions for each inverse. For the lower bound take
$T=\ZZ/m\ZZ$, $2\le m\le N$, and $p*q=ap+bq$ for arbitrary units
$a,b$. A fixed word acts by a matrix $A$ on the column of slot values.
Write $e_i$ for the standard vectors and $\mathbf1$ for their sum.
With identity input and constant output the starting triple $e_1$
forces $Ae_1=e_1$. With constant input and identity output the triple
$e_3$ forces $Ae_3=e_1+e_3$. Taking both readings to be the identity
forces $A\mathbf1=\mathbf1$. Hence $Ae_2=e_2-e_1$ and $\det A=1$.
A right translation multiplies the determinant by $a$, a left one by $b$.
For each $2\le j\le k$ choose $m=j^2$ and $(a,b)=(1+j,1)$ or
$(1,1+j)$. The order of $1+j$ is $j$ by the binomial expansion.
This gives the divisibilities. The word is nonempty by the test on $e_3$.
Finally $\binom{k}{r}$ divides $E_k$ for each $r$, since the exponent
of a prime $p$ in the binomial coefficient is a sum of at most
$\lfloor\log_p k\rfloor$ terms, each zero or one, by counting multiples
of $p^j$ in the three factorials. The largest coefficient is at least
$2^k/(k+1)$.
\end{proof}

The distinction here is between one fixed instruction sequence for all
readings and all tables, and a shortest program for a given instance.
The maximum of the instance minima is at most $3n$ and at least
$2\sqrt n/3$ along $n=9^k$. Its general growth rate remains open here.

\subsection{A local sufficient condition}
Allow partial or multivalued productions $C(p,q,r)$ with replacement
$r$ and either input held. For fixed $p$ suppose the pairs $(i(q),i(r))$
form the graph of a partial injection. For fixed $q$ impose the same
condition on $(o(p),o(r))$. These are conditions on readings only.

\begin{proposition}[Local return]\label{prop:local}
For an initial triple as in \eqref{eq:slots}, suppose one can undo the first three
productions in the following list, in order, and perform the fourth:
\begin{equation}\label{eq:partial}
 C(P,Z,X),\qquad C(A,Z,Y),\qquad C(A,B,Z),\qquad C(P,B,W).
\end{equation}
The held pieces for these steps are $Z,Z,A,B$, respectively.
If the third and second productions can then be replayed, holding
$A$ and $Z$ respectively, this gives a six-step completion.
\end{proposition}
\begin{proof}
Injectivity at held $Z$ gives $o(P)=o(A)$, and at held $A$ gives
$i(Z)=i(B)$. Single-valuedness at held $P$ and held $B$ gives
$i(W)=i(X)$ and $o(W)=o(Z)$. The two replays restore the actual values.
\end{proof}

Only existence of some replacement for $(P,B)$ is required.
For uncontrolled choices the certificate gives a possible execution.
A guarantee for all choices would require continuation and restoration
after every allowed intermediate outcome.

\section{Obtaining stable readings from observations}\label{sec:observe}
One may have only a raw reading $f:T\to S$. We refine it using all
left translations for an input, or all right translations for an output.
Write $\mathcal L$ for the chosen family, and let $\mathcal P_j$ identify
$x,y$ precisely when
\begin{equation}\label{eq:tests}
 f(Fx)=f(Fy)\quad\text{for every word $F$ of length at most $j$ in
 $\mathcal L$}.
\end{equation}
The empty word is included. The intersection over $j$ defines
$\mathcal P_\infty$. These tests quantify over available translations
as mathematical maps. Access to all their parameters is a separate
experimental assumption.

This is Moore refinement of a deterministic machine, with a letter for
each held operand \cite{Moore}. The special feature here is that the
letters are permutations and any state can be sent to any other by a
single letter. A different use of stable partitions for binary operations
involves iterating products of sets \cite{Nasser}. In \eqref{eq:tests}
each letter uses a specified held operand and both states see the same word.
Skobelev and Skobelev \cite[Theorem~3]{Skobelev} consider quasigroup
Moore machines with a permutation as output map. Here $f$ can identify
many states, and even two colours suffice to attain the bounds below.

\begin{proposition}[Coarsest stable refinement]\label{prop:stable}
$\mathcal P_\infty$ is the coarsest refinement of $\mathcal P_0$
preserved by every letter. If all letter orbits are finite cycles, each
letter also reflects this equivalence. For finite $T$ the stable blocks
have a common size $h$.
\end{proposition}
\begin{proof}
Prefixing a test by one letter gives preservation. Any preserved
equivalence refining the initial one gives equality after every word
by induction. Reflection follows by returning a pair of points
simultaneously as in Proposition~\ref{prop:cycles}. Each letter then
carries a stable block bijectively to a stable block. One-letter
transitivity gives the asserted uniformity.
\end{proof}

For the rest of this section put $n=|T|<\infty$ and let
$D$ be the first $j$ with $\mathcal P_j=\mathcal P_{j+1}$.
To pass to the next partition, record a state's current block and the
current block of its image under each letter. This proves that equality
at one round implies stability forever. Counting blocks gives
$D\le n-|\mathcal P_0|$. We obtain an exact minimum for the number
$n/h$ of stable blocks required to sustain a given number of strict rounds.

\begin{theorem}[Sharp refinement thresholds]\label{thm:depth}
For either orientation of a finite quasigroup the following bounds hold:
\begin{equation}\label{eq:threshold}
 \begin{aligned}
 D\ge 2d+1\quad&\Longrightarrow\quad n/h\ge 3\cdot2^d &&(d\ge0),\\
 D\ge 2d\quad&\Longrightarrow\quad n/h\ge 5\cdot2^{d-1} &&(d\ge1).
 \end{aligned}
\end{equation}
Each threshold is attained with equality in the depth and size, for
every integer $h\ge1$, using just two initial colours.
\end{theorem}

\begin{proof}[Proof of the lower bounds]
Let $M_j,m_j$ be the largest and smallest block sizes, continuing the
sequence unchanged after stabilization. Each letter sends any
$\mathcal P_{j+1}$-block injectively into one $\mathcal P_j$-block.
Choose a letter taking a member of the largest such source block into
a smallest target block. Thus $M_{j+1}\le m_j$. At any strict round
a split gives a child of size at most half its parent's size. Consequently
\begin{equation}\label{eq:halve}
 M_{j+2}\le m_{j+1}\le M_j/2\qquad(0\le j<D).
\end{equation}
In particular, iterating from index zero or one yields
\[
 D\le\min\{2\lfloor\log_2(M_0/h)\rfloor,\ 1+2\lfloor\log_2(m_0/h)\rfloor\}.
\]
For $D\ge2d+1$ iteration from $j=0,1$ gives
$M_0\ge2^{d+1}h$ and $m_0\ge M_1\ge2^dh$. There must be at least two
initial blocks, as one colour never splits. Their sizes give the first bound.

For $D\ge2d$ set $t=2^{d-1}h$. Then $m_0\ge M_1\ge2t$ and
$m_1\ge M_2\ge t$. Three initial blocks give at least $6t$ points.
If both of two blocks split at the first round, there are at least
four children, one of size at least $2t$ and each other of size at
least $t$. It remains to treat two blocks with $A$ intact and $B$ split.
Some letter sends $A$ into $B$, so $|A|\le|B|$. Equality would force
every letter to permute the two blocks, contrary to the split.
For that letter the preimage of $A$ is contained in $B$, has size
$|A|$ and is a union of first-round blocks. Its nonempty complement
in $B$ contains at least $t$ points. Thus $n\ge2|A|+t\ge5t$.
\end{proof}

\subsection{Tables attaining all thresholds}
We give the constructions for left translations. The opposite product
handles right translations. In each case write
\[
 T=Q\times\FF_2^k,\qquad (b,v)*(a,u)=(c,w).
\]
The raw observation is membership of $a$ in $A=\{0,1\}$ or in
$B=Q\setminus A$. Write $\oplus$ for binary addition and $\sigma$
for the cyclic left shift $(u_2,\ldots,u_k,u_1)$, the identity for
$k\le1$. Put $u_1=0$ for the empty vector whenever a bit is used
as a switch.

\paragraph{Even depth $2d$.}
Set $k=d-1$, $Q=\{0,1,2,3,4\}$ and use the following Latin square,
with rows indexed by $b$ and columns by $a$ in increasing order:
\[
 (\pi(b,a))_{b,a}=
 \begin{pmatrix}
 0&1&2&3&4\\
 1&0&4&2&3\\
 2&3&0&4&1\\
 3&4&1&0&2\\
 4&2&3&1&0
 \end{pmatrix}.
\]
Put $c=\pi(b,a)$ except that on $A\times A$ set
$c=\pi(b,a)\oplus u_1$. Put $w=v\oplus Su$, where $S=\sigma$
if $a\in A$ and $c\in B$, and $S$ is the identity otherwise.
For fixed $(a,u)$ the switch only permutes the two $A$-entries
in an affected column, so $c$ determines $b$ and $w$ gives $v$.
For fixed $(b,v)$, $c$ locates $a$ uniquely except possibly when
$b,c\in A$. In that case $a\in A$, $S$ is the identity, and $w$
recovers $u$ before the switch is undone. In the other cases $S$
is known and invertible. Thus the product is Latin.

In the first round the two $A$-labels remain together, and the three
$B$-labels separate by their distinct column patterns of membership
in $A$. In the second round any row in $B$ separates the two $A$-labels
by distinct $B$-entries. No bit has yet been seen, since the only
bit-dependent change of label was within the undivided $A$-block.
Thus $\mathcal P_2$ reads exactly $a$.

\paragraph{Odd depth $2d+1$.}
Set $k=d$, $Q=\ZZ/3\ZZ$, $B=\{2\}$ and $s=a+b\bmod3$.
For $k=0$ use $c=s$ and the empty vector. For $k\ge1$ use the following
rules, with $[E]$ the bit of a condition $E$:
\begin{align*}
 s=2:\quad &c=2,\qquad
 w=\begin{cases}v\oplus\sigma u & a\in A,\\v\oplus u&a=2,\end{cases}\\
 s\in A:\quad &c=s\oplus v_1\oplus [b=0]u_1,\qquad
 w_1=u_1\oplus
 \begin{cases}v_1&a=2,\\ [b\ne0]&a\in A,\end{cases}\\
 &w_j=u_j\oplus v_j\qquad(2\le j\le k).
\end{align*}
When $c=2$ either hold determines the other label and vector directly.
Suppose $c\in A$. With $(b,v)$ fixed and $b\ne0$, $c$ determines
$s$, then $a$, then $w$ recovers $u$. If $b=0$, we have $a\in A$
and $w_1=u_1$, so again inversion is unique. With $(a,u)$ fixed
and $a=2$, $w_1$ gives $v_1$, hence $s$ and $b$. For $a\in A$,
the two possible $b$ with $s\in A$ consist of zero and one nonzero
choice. The bit $w_1$ distinguishes these, and $c$ gives $v_1$.
The other bits are then immediate. This proves the Latin property.
As $c=2$ precisely when $a+b=2\bmod3$, the first round reads
exactly $a$.

\begin{proof}[Proof of attainment in Theorem~\ref{thm:depth}]
Let $j_0=2$ for the even table and $j_0=1$ for the odd table.
We claim that round $j_0+2r$ reads exactly $a,u_1,\ldots,u_r$
for $0\le r\le k$. If $r<k$, the next round additionally reads
$u_{r+1}$ exactly on $A$.

The starting round was verified above. For $r=0$ and $k>0$, the
letter with $b=0$ and $v=0$ reveals $u_1$ in the new label on $A$,
and labels on $B$ are independent of $u$. For $1\le r<k$ a letter
sending a given $a\in A$ into $B$ exists in both tables. There the
$r$th output bit is $v_r\oplus u_{r+1}$. For unshifted entries, the label and the first $r$ output bits depend
only on the held operand, $a$ and the first $r$ bits of $u$.
No shift occurs from $B$.
This proves the intermediate description. One more round reads
$u_{r+1}$ on $B$ by choosing a letter into $A$ and using its
unshifted bit, which differs from $u_{r+1}$ by a known bit.
No later bit can appear, since every shifted entry ends in $B$,
where the preceding partition reads only $r$ bits. This completes the
induction. All stated splits are strict and the final partition is
discrete, giving depths $2+2k$ and $1+2k$ respectively.

For general $h$, take the direct product with addition on $\ZZ/h\ZZ$
and ignore this coordinate in the observation. All words project, and
every projected word lifts. Thus every block size is multiplied by $h$
at every round, with unchanged depth.
\end{proof}

For example, starting with two colours, depths $1,2,3,4,5,6$ first
occur at $3,5,6,10,12,20$ stable classes, respectively. These are
minima over all tables. The theorem does not assert attainability
at every larger prescribed order.

\subsection{What the stable readings guarantee}
With the two orientations used separately, Proposition~\ref{prop:stable}
supplies \eqref{eq:sides} for the two refined readings. Completion applies
when the corners agree in these readings. Projecting to coarser labels
can create additional triples for which it gives no conclusion.

For example, assign $0,1,2,3$ in the additive group $\ZZ/4\ZZ$
the readings $(a,b),(u,b),(a,v),(u,w)$, respectively, with distinct
labels on each side. The input is parity. The two values with output $b$
are distinguished by adding one, and $(u,v)$ is absent. Conversely, on
the pairs of positive integers $(x,y)$ with $x\ge y$, coordinatewise
addition satisfies both comparisons and the translations are injective.
The corners $(1,1),(2,1),(2,2)$ lack $(1,2)$. Here the translations
are not onto and the needed inverse moves need not exist.

\begin{corollary}[From two raw readings to a program]\label{cor:raw}
On a finite quasigroup of order $n$ let the raw input and output have
largest block sizes $M_i$ and $M_o$. For the input use left translations
and for the output use right translations. If $X,Y$ agree on the output
tests and $Y,Z$ on the input tests up to length
\[
 J=2\lfloor\log_2\max\{M_i,M_o\}\rfloor ,
\]
the six instructions of Proposition~\ref{prop:transport} produce a
configuration agreeing with $X$ on every input test and with $Z$ on
every output test, with both helpers restored.
\end{corollary}
\begin{proof}
Both partitions stabilize by round $J$ by \eqref{eq:halve}, since
each final block has size at least one. Use the stable classes as
the two readings in Proposition~\ref{prop:transport}.
\end{proof}

The depth bound concerns the longest word required in the tests.
It does not count all such words as a single experiment. For an
explicit table one can form the partitions directly. At each round
each state has a signature of length $n+1$, comprising its current
block and the blocks reached under each of the $n$ letters. With
blocks numbered from $1$ to $n$, stable counting sorts from the
last field to the first group equal signatures in $O(n^2)$ time
per round. Thus both partitions can be computed in $O(n^2\log(n+1))$
time and $O(n^2)$ space with unit-cost table access and integer labels.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
Generative AI was used in the literature search, in developing and
checking arguments and examples, in writing and testing the enumeration
code, and in drafting and editing the exposition.

\end{document}